\documentclass[11pt]{article}
\usepackage[margin=1in,letterpaper]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\hypersetup{pdftitle={Binary affine coverings with one extra block},
            pdfauthor={Eric Dwares}}
\author{Eric Dwares}
\date{24 December 2026}
\title{Binary affine coverings with one extra block}
\begin{document}
\maketitle
\renewcommand{\abstractname}{\normalsize Abstract}
\begin{abstract}
\normalsize
Let \(m\ge4\) and \(n=2^{m-1}\). Every covering of the \(m\)-subsets
of \(2n\) points by at most \(4n-1\) blocks of size \(n\) contains
all the affine hyperplanes of a binary \(m\)-space on those points.
Comparing the blocks shared by two such point links, we prove
\(C(2n+1,n+1,m+1)\ge 8n-3\). In particular, \(C(17,9,5)\ge61\)
and \(C(33,17,6)\ge125\).
\end{abstract}

\section{Introduction}
A \((v,k,t)\) covering is a family of \(k\)-subsets of a \(v\)-set
such that every \(t\)-subset lies in a member. Write \(C(v,k,t)\)
for the least possible number of blocks. We allow repeated blocks and
count occurrences. The link of a point consists of the blocks containing
it, with that point removed. Its size is the degree of the point.

Throughout let \(m\ge4\) and \(n=2^{m-1}\). The \(4n-2\) affine
hyperplanes of \(\F_2^m\) form an optimal \((2n,n,m)\) covering
by Gordon, Kuperberg and Patashnik \cite[Theorem 3]{GKP}. See also
Horsley and Singh \cite[Section 4]{HS}. Indeed, any \(m\) points span an affine subspace
of dimension at most \(m-1\), and the matching lower bound follows
from Sch\"onheim's inequality \cite{S}. For the related question of varying the number of points at fixed strength four, see Zarco \cite[Section 8]{Z}. Here we fix the number of points in each dimension and ask how much freedom one additional block permits.

\begin{theorem}\label{rigid}
Every \((2n,n,m)\) covering with at most \(4n-1\) blocks consists,
after relabelling, of the affine hyperplanes of \(\F_2^m\) and at
most one further block.
\end{theorem}

\begin{theorem}\label{bound}
For every \(m\ge4\) we have \(C(2n+1,n+1,m+1)\ge 8n-3\).
\end{theorem}

For comparison, Horsley and Singh \cite[Theorem 6]{HS} with \(s=2\)
give
\[
 \ceil{\frac{4n^2(2n+1)}{n^2+n+2}}
 =\ceil{8n-4-\frac{12n-8}{n^2+n+2}}.
\]
Here the lower bounds on pair, triple and quadruple degrees are
\(2n-1,n-1,n/2-1\), respectively, so \(d=0\) and \(a_2=n/2\)
in their notation. Theorem~\ref{bound} improves this lower bound by
two at \(n=8\) and by one for every \(n\ge16\). In particular, we raise
59 to 61 for \(C(17,9,5)\), 124 to 125 for \(C(33,17,6)\), and
252 to 253 for \(C(65,33,7)\). The starting values 59 and 124 also
appear in the La Jolla Coverings Repository \cite{LJ}, version 1.2.1, released on 10 November 2026.

We use the minimum-degree link reduction of Gippini Requeijo
\cite[Section 3]{G}. As in \cite{D}, we require the two links to
agree on the blocks they share. We first recover complementary
pairs of blocks by bounding the number of exceptional intersections.
We then identify the resulting design and count the coverage lost
when two links have these complementary pairs.

\section{Complementary pairs}

Consider an $m$-covering on $2n$ points with blocks of size $n$. We call each block occurrence a row. For $1\le s\le m$, any specified $s$ points occur together at least $L_s=2^{m-s+1}-1$ times. Start at $L_m=1$. In the downward step with $1\le s<m$, each row through the $s$ points counts $n-s$ of their one-point extensions. Thus the lower bound is
\[
 \left\lceil\frac{2n-s}{n-s}(2^{m-s}-1)\right\rceil
 =2^{m-s+1}-1,
\]
since $0<s(2^{m-s}-1)\le n-s$ by $s\le2^{s-1}$. At $s=0$ the resulting bound is $4n-2$.

Call a point \emph{light} in this local covering if it lies on $2n-1$ rows. Suppose the local covering has $4n-2$ or $4n-1$ rows. Let $G$ be the set of light points, $g=|G|$. In the first case $g=2n$. In the second there are $n$ excess incidences, so $g\ge n$.

\begin{lemma}\label{light}
The link of a light point \(y\) is a symmetric
\(2\)-\((2n-1,n-1,n/2-1)\) design. Two distinct row occurrences
sharing a light point intersect in exactly \(n/2\) points.
\end{lemma}
\begin{proof}
Among the rows through \(y\), each other point occurs at least
\(n-1\) times and each pair of other points at least \(n/2-1\)
times. The average counts are respectively
\[
 \frac{(2n-1)(n-1)}{2n-1}=n-1,\qquad
 \frac{(2n-1)\binom{n-1}{2}}{\binom{2n-1}{2}}=n/2-1.
\]
Thus both lower bounds hold with equality throughout. The square incidence matrix \(M\) of the link,
with blocks indexing rows, satisfies
\(M^\top M=(n/2)I+(n/2-1)J\), where \(J\) is the all-ones
matrix. Thus \(M\) is invertible and, by regularity, commutes with
\(J\). Conjugating gives the same formula for \(MM^\top\).
Restoring \(y\) proves the second assertion.
\end{proof}

\begin{lemma}\label{force}
If a row \(R\) contains \(q\) light points with \(g/3\le q<g\),
its complement is a row.
\end{lemma}
\begin{proof}
Choose $y\in G\setminus R$. Index the $2n-1$ rows through $y$ by $i$. Put $r_i=|R\cap R_i|$, $d_i=r_i-n/2$, and $u_i=|G\cap R\cap R_i|$. The derived design at $y$ yields
\[
 \sum_i r_i=n(n-1),\qquad
 \sum_i r_i(r_i-1)=n(n-1)(n/2-1).
\]
Consequently
\[
 \sum_i d_i=-n/2,\qquad \sum_i d_i^2=n^2/4.
\]
Whenever $u_i>0$, the common light point forces $d_i=0$. Otherwise $d_i\le n/2-q<n/4$. We have
$\sum_i u_i=q(n-1)$ and $\sum_i u_i^2=q[n(q+1)/2-q]$. By Cauchy--Schwarz the number of zero $u_i$ is at most
\[
 2n-1-\frac{q^2(n-1)^2}{q[n(q+1)/2-q]}
 =\frac{n(2n-1-q)}{n(q+1)-2q}\le \frac{5n-3}{n+1}<5,
\]
using $q\ge n/3$. Thus there are at most four nonzero $d_i$. For four integer squares summing to $0\pmod 8$, each integer is even, since squares modulo eight are $0,1,4$. Pad with zeros and divide all four entries by two repeatedly until the sum of squares is four. This is possible since $n/2$ is a power of two. The entries now sum to $-2$. Up to order the possibilities are $(-2,0,0,0)$ and $(-1,-1,-1,1)$. The latter would give an original entry $n/4$, excluded above. Hence some $r_i=0$, and the complementary row of $R$ occurs.
\end{proof}

\begin{lemma}\label{core}
There are \(2n-1\) complementary pairs, called the core, and at
most one remaining row. Any remaining row misses \(G\).
\end{lemma}
\begin{proof}
Pair each row covered by Lemma~\ref{force} with its complement,
counting each pair once. Whenever both sides meet $G$, neither can be repeated by the intersection rule through a light point. The leftover rows therefore have $q<g/3$ or $q=g$. The sum of $q-g/2$ over unpaired rows is zero for $4n-2$ rows and $-g/2$ for $4n-1$ rows, since each light point occurs $2n-1$ times.

For $4n-2$ rows a full $q=g$ row is impossible since $g=2n$. No row is left.

For $4n-1$ rows, if there is no full row, every unpaired row contributes strictly less than $-g/6$. The number left is odd and less than three. The only leftover has $q=0$, forcing $g=n$.

If a full row occurs, then $g=n$ and that row is $G$. Every other row meeting $G$ intersects it in $n/2$ and is paired with its unique complement. The remaining rows are $G$ and copies of its complement. If there are $c$ such copies then $(1-c)g/2=-g/2$, giving $c=2$, so again one row disjoint from $G$ remains after pairing.

In every case the core consists of $2n-1$ complementary pairs. For any two different pairs, orient both to contain some fixed light point. These two rows intersect in $n/2$, and complementing either preserves this size. In particular all core rows are distinct. The optional extra row may coincide with a core row.
\end{proof}

\section{Identifying the core}
The last step uses the Hadamard matrix characterization of Bakry and
Huet \cite[Proposition 2.3]{BH}. We derive the required sign condition
from coverage of four points and include the short argument here.
\begin{proof}[Proof of Theorem~\ref{rigid}]
Take a light point $y$. Orient each complementary pair to contain $y$ and represent the chosen block by its sign vector, positive on the block and negative elsewhere. Adjoin the all-positive row. By Lemma~\ref{core} and the intersection rule, this gives a square matrix of order $2n=2^m$ with orthogonal rows, hence orthogonal columns. The column of $y$ is constant.

For distinct columns $a,b,c$ different from $y$, at least $L_4=n/4-1$ core rows contain all of $y,a,b,c$, by the lower bound on quadruple degrees, since the possible extra row misses $y$. Including the adjoined row, at least $n/4$ rows are positive in all three columns. By expanding the product of their three positive indicators, that count is
$[2n+\langle ab,c\rangle]/8$, where $ab$ is entrywise multiplication. Thus $\langle ab,c\rangle\ge0$. Fix distinct nonconstant columns $a,b$. The coefficients of $ab$ along $a,b,y$ vanish by orthogonality. All coefficients of $ab$ in the orthogonal column basis are therefore nonnegative. Their sum is one by the all-positive row, and their squared sum is one by equality of norms. Exactly one is one. Hence the columns are a group under multiplication, also allowing equal columns and the identity.

Since every element squares to the identity and there are $2^m$ elements, this abelian group is isomorphic to $\mathbb F_2^m$. Each row is a distinct sign character of the group. Removing the trivial character and including both signs of each remaining row gives exactly the affine hyperplanes. Every $m$ points lie in a hyperplane because their affine span has dimension at most $m-1$. In particular the extra row is redundant for coverage.
\end{proof}

\section{Two small links}
Now let \(\cB\) be a \((2n+1,n+1,m+1)\) covering on \(V\),
with \(b\) blocks. Every point has degree at least \(4n-2\)
by the lower bound for its link. Call it \emph{small} if it has
degree \(4n-2\) or \(4n-1\).

\begin{proposition}\label{two}
If \(x,y\) are distinct small points then every point outside
\(\{x,y\}\) has degree at least \(5n-6\), and
\[
 b\ge 10n-19+\ceil{\frac{21}{n+1}}.
\]
\end{proposition}
\begin{proof}
Put \(W=V\setminus\{x,y\}\). Consider the traces on \(W\) of
the blocks containing both roots \(x,y\). By Theorem~\ref{rigid},
the core at \(x\) supplies \(2n-1\) such traces, one from each
complementary pair. They form a symmetric \(2\)-\((2n-1,n-1,n/2-1)\)
design \(\cD\), by Lemma~\ref{light} applied to the core alone.
In particular, \(y\) is light in the core at \(x\), even if an
extra block contains both roots. The shared list has length \(2n-1\)
or \(2n\), so either both links have an extra shared trace or neither
does. If present, this extra trace consists precisely
of the points occurring \(n\) times in the full trace list, since
the core contributes \(n-1\) occurrences per point. Thus the two roots
determine the same core traces as a multiset. If the extra trace
repeats one of them, we may align the copies.

For each \(S\in\cD\), write \(T=W\setminus S\). Complementation in
the two links lets us reserve three blocks
\[
 \{x,y\}\cup S,\qquad \{x\}\cup T,\qquad \{y\}\cup T.
\]
These are distinct occurrences across all the choices of \(S\).
Call all other blocks residual, including any unused blocks at the roots.

Fix distinct \(z,w\in W\) and let \(h\) count residual blocks
containing both. Put \(U=W\setminus\{z,w\}\) and intersect every block
through this pair with \(U\). The resulting sets cover each
\((m-1)\)-subset \(A\) of \(U\), since some original block contains
\(A\cup\{z,w\}\).
Of the traces \(S\), exactly \(n/2-1\) contain the pair, and
\(2n-1-2(n-1)+(n/2-1)=n/2\) avoid it. In the latter case the two
blocks from \(T\) have identical projections. A trace containing just one of \(z,w\) supplies no
block through both. Discard one copy from each projected pair,
retaining all residual occurrences. We are left with \(n/2-1\) sets of size \(n-3\), \(n/2\) sets of size
\(n-2\), and \(h\) sets of size at most \(n-1\).

Each of the \(2n-3\) points occurs in at least
\(C(2n-4,n-2,m-2)\ge n-2\) of these sets, by taking its link
and enlarging short blocks. For the inequality apply Sch\"onheim's
recursion. The ratios \((2n-4-i)/(n-2-i)\) exceed two for
\(1\le i\le m-3\). Starting with one at strength zero, these
\(m-3\) steps give at least \(2^{m-2}-1\), and the outer ratio
at \(i=0\) is two. Counting incidences yields
\[
\begin{aligned}
 (2n-3)(n-2)&\le (n/2-1)(n-3)+(n/2)(n-2)+h(n-1)\\
 &=\tfrac12(2n-3)(n-2)+h(n-1).
\end{aligned}
\]
If \(h\le n-3\), the shortfall is at least
\[
 \tfrac12(2n-3)(n-2)-(n-3)(n-1)=n/2>0.
\]
It follows that \(h\ge n-2\).

Fix \(z\) and sum over \(w\in W\setminus\{z\}\). Each residual block
through \(z\) counts at most \(n\) times, so there are at least
\(\ceil{(2n-2)(n-2)/n}=2n-5\) such blocks. The reserved blocks supply
\((n-1)+2n=3n-1\) more. Thus \(z\) has degree at least \(5n-6\).
Summing degrees gives
\[
 b\ge\ceil{\frac{2(4n-2)+(2n-1)(5n-6)}{n+1}}
 =10n-19+\ceil{\frac{21}{n+1}}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bound}]
With two or more small points, Proposition~\ref{two} gives a bound
strictly greater than \(8n-3\) for \(n\ge8\). Otherwise the degree sum
satisfies
\[
 (n+1)b\ge4n(2n+1)-2=(8n-4)(n+1)+2.
\]
In either case \(b\ge8n-3\).
\end{proof}

For \(C(17,9,5)\), the projection in Proposition~\ref{two} leaves
three 5-sets and four 6-sets from the reserved blocks. The 13 points
need at least six occurrences each, so \(39+7h\ge78\), forcing
\(h\ge6\). Two points of degree below 32 would therefore force at
least 64 blocks. Theorem~\ref{bound} gives 61 without any degree assumption.

\section*{Supplementary material}
The proofs are self-contained. Supplement~\cite{checks} gives optional
arithmetic checks and tests the shared traces and projections in
dimension four.

\section*{Acknowledgement}
OpenAI ChatGPT and Codex developed the argument, performed arithmetic
checks, and drafted the text under the author's direction. The proof uses
no computer enumeration.

\end{document}